\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Prescribed Leaf Insertions and the Displacements of Permutations}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
We prove that spreading two equal or consecutive sums of a permutation outward by one always gives another permutation sum multiset. A chip process then yields a sufficient density test for repeated leaf parents at a regular gap. For a vacant interval with distinct parents on both sides and missing lengths $1,\ldots,n$, we obtain an exact criterion with one exceptional pattern. Two equally weighted assignments suffice whenever fractional completion is possible.
\end{abstract}
A graceful order uses ranks $0,\ldots,m$ and differences $1,\ldots,m$ once each \cite{rosa}. We keep the old order, so failures have the restricted meaning discussed in \cite{obs}. Reversal identifies displacements with shifted antidiagonal sums. This connects insertion to Skolem sets and permutation X-rays \cite{nordh,xray}. Multiplicities are essential here. We first give a direct gap construction, then handle the permutations arising from one block. The final section uses Wu's four-column theorem \cite{wu}.

\newtheorem{theorem}{Proposition}
\section{Exact leaf patterns from gap assignments}
A fixed graceful labeling gives exact constructions for structured demands, including small ones. We determine when the specified insertion procedure realizes those demands.

\begin{theorem}\label{gap}
Let $T$ be a gracefully labeled tree on ranks $0,\ldots,m$, with $m\ge1$. Form a graph on the $m$ gaps $0,\ldots,m-1$ by replacing every edge $e=(x,y)$, $x<y$, by the gap edge $(x,y-1)$. There is a bijection $k$ from original edges to gaps such that $k(e)\in\{x,y-1\}$ exactly when each component of this gap graph is unicyclic, with a loop counted as a cycle.

Fix such a bijection. Associate a parent $p(e)=y$ if $k(e)=x$, and $p(e)=x$ otherwise. For the unique edge of length one either parent is allowed. Let $e_d$ denote the edge of difference $d$, and choose positive integer widths $w_0,\ldots,w_{m-1}$. If
\[
 \sum_{i=x}^{y-1}w_i
   =\sum_{d=1}^{y-x} w_{k(e_d)}
 \quad\text{for every }e=(x,y),
 \tag{*}\label{widths}
\]
then attaching exactly
\[
 c_v=\sum_{e:\,p(e)=v}\bigl(w_{k(e)}-1\bigr)
\]
leaves at each original vertex $v$ gives a graceful tree. Every uniform choice of widths satisfies \eqref{widths}. For $m\ge2$ there is a nonconstant nonnegative integer solution $u$ of the homogeneous system \eqref{widths}; consequently all widths $w_i=1+s+t u_i$, $s,t\in\mathbb Z_{\ge0}$, give such extensions.
\end{theorem}
\begin{proof}
An edge-to-incident-gap bijection restricts to each connected component and equates its numbers of edges and vertices. A finite connected graph with these equal counts is unicyclic. Conversely orient the attached trees away from the unique cycle, assigning every such edge to its head, and orient the cycle cyclically. A loop is assigned to its vertex. Every gap is assigned once.

Put $X_0=0$ and $X_t=\sum_{i<t}w_i$. Retain each original edge between $X_x$ and $X_y$. In gap $k(e)$ place leaves at all its interior integer ranks and attach them to $X_{p(e)}$. These leaves together with their associated original edge supply precisely the interval
\[
 [X_y-X_x-w_{k(e)}+1,\ X_y-X_x].
\]
This holds at either end gap, and at either parent for a length-one edge. The gap bijection uses all new vertex ranks exactly once. There are $\sum_i w_i$ edges in the resulting tree. The equations \eqref{widths} say that the right endpoint of the interval for $e_d$ is $\sum_{j\le d}w_{k(e_j)}$. Its length is $w_{k(e_d)}$, so the intervals tile $[1,\sum_iw_i]$ in increasing order of the original differences.

For completeness, the equations are also necessary for these intervals to tile in that particular order. Without prescribing their order, their pairwise disjointness is the exact test, since all differences lie in the palette and their interval sizes sum to its cardinality.

Uniform widths satisfy the equations because the interval of gaps of an edge of length $d$ contains $d$ gaps. The equations for $d=1$ and $d=m$ are identities, the latter because the edge of maximum difference has endpoints zero and $m$, and $k$ is a bijection. Thus for $m\ge2$ at most $m-2$ homogeneous equations constrain $m$ rational variables. The solution space has dimension at least two and contains the all-ones vector. Choose a nonconstant rational solution, subtract its minimum coordinate times the all-ones vector, and clear denominators. The resulting $u$ is nonconstant and nonnegative. Linearity now gives the asserted widths. This asserts independence of the two width parameters; aggregation at parents may identify some of their demand vectors.
\end{proof}

For a concrete example take the original edges
\[
 \{(0,4),(1,4),(0,6),(0,5),(3,5),(2,3)\}.
\]
The gaps assigned to these edges in the displayed order are $0,1,5,4,3,2$, with respective parents $4,4,0,0,5,3$. The widths $(1,1,1,2,1,3)$ yield original ranks $X=(0,1,2,3,5,6,9)$. There is one added leaf at old vertex 5 and two at old vertex 0. Their labels are 4, 7 and 8, supplying differences 2, 7 and 8. The original edges supply differences 5, 4, 9, 6, 3 and 1.

Some resulting leaves may instead become branch vertices by simultaneous reflections. If a new leaf at rank $z$ has parent rank $p$, replace that parent by $2z-p$ when this is an existing rank. This preserves its edge difference. Direct each added vertex toward its chosen parent. The resulting graph is a tree exactly when these arrows contain no directed cycle among the new vertices: otherwise every arrow path reaches the connected old core. A directed cycle of length two also duplicates an undirected edge and fails this condition. In particular one may independently make any selection of available moves all pointing toward smaller ranks, or all toward larger ranks. Any directed cycle would consist entirely of moved vertices, and such a cycle is incompatible with strict monotonicity.

\paragraph{Two individually regular gaps.}
For a graceful labeling $f$ on $0,\ldots,n-1$, call a gap
$g\in\{0,\ldots,n\}$ regular if opening it leaves the old edge
lengths distinct. Its crossing indicators, ordered by length $d$,
must be a suffix: a descent $1,0$ is exactly a collision of two
consecutive lengths. Thus an edge crosses $g$ precisely when
$d\ge a_g$, for some $1\le a_g\le n$; exterior gaps have
$a_g=n$. Choose two regular gaps $g\le h$, allowing equality,
and write $a=a_g$, $b=a_h$. The old rank $p$ moves to
$s(p)=p+\mathbf 1_{p\ge g}+\mathbf 1_{p\ge h}$, so length $d$ becomes
\[
 d+\mathbf 1_{d\ge a}+\mathbf 1_{d\ge b}.
\]
These lengths strictly increase and omit exactly
$A=\min(a,b)$ and $B=\max(a,b)+1$ from $1,\ldots,n+1$.
Consequently leaves at prescribed parents $u,v$, assigned new slots
$g,h+1$, give a graceful extension exactly when
\[
 \{|s(f(u))-g|,\ |s(f(v))-(h+1)|\}=\{A,B\}.
\]
One may try both assignments of slots to parents.

The two crossing sets are nested. With old rank blocks
$L=[0,g)$, $M=[g,h)$ and $R=[h,n)$, $a<b$ forbids $M$--$R$
edges, whereas $a>b$ forbids $L$--$M$ edges. Distinct gaps with
equal thresholds would isolate $M$ from its complement, so by
connectivity they must be the exterior pair $(0,n)$.
This criterion allows genuinely simultaneous constructions:
for old edges $01,02$ and gaps $1,2$, the final edges
$02,04,14,32$ are graceful, but deleting either new vertex
and compressing labels gives repeated edge lengths.
\subsection{Multiple regular gaps}

More generally sort the \(r\) gaps with repetitions as \(g_i\) and sort their thresholds independently as \(a_{(i)}\), starting at one. Then the vacant ranks are \(g_i+i-1\) and the missing lengths are \(a_{(i)}+i-1\). Indeed the surviving length \(d\) increases by the number of thresholds at most \(d\). This skips exactly the claimed values, including thresholds at the upper end. Form a bipartite graph between vacancies and missing lengths, giving each pair one edge of color \(p\) for each permitted parent at shifted distance equal to that length. A perfect matching with the prescribed color counts is necessary and sufficient, by reading each matched edge as one leaf. This test permits repeated parents.

For \(n\) copies of one gap \(g\) of threshold \(A\), and parents of old ranks \(p<g\), the slot \(g+j\) gives length \(g+j-p\). Thus the index of this length in the missing block is \(j+(g-A-p)\). Completion asks for a permutation with displacements \(g-A-p\) in the required multiplicities. In particular their mean must be zero. We now give a sufficient density condition, followed by an exact result for a different geometry with parents on both sides.

\subsection{Spreading permutation sums}

\textbf{Theorem 1.} Suppose \(S\) is the multiset of \(i+p(i)\) for a permutation \(p\) of \(0,\ldots,N\). Select two entries of \(S\) with values \(h\le k\le h+1\). Replacing them by \(h-1,k+1\) gives the multiset of sums of another permutation of \(0,\ldots,N\). There is no restriction on the other entries.

\textbf{Theorem 2.} Let \(D\) be a list of \(n\) integers of sum zero. If each integer interval \([a,b]\) inside the hull of \(D\) contains at least \(\lfloor(b-a)/2\rfloor\) entries of \(D\), counting multiplicities, there is a permutation \(\pi\) of \(0,\ldots,n-1\) with displacements \(\pi(i)-i\) forming \(D\).

Equivalently, for the sorted list \(d_0\le \cdots \le d_{n-1}\) the sufficient condition is \[
 d_j-d_i\le 2(j-i)+1\qquad (i<j).
\] In particular \textbf{arbitrary positive multiplicities on an interval work whenever the mean is zero, even with isolated missing ranks}. Gaps of three are also allowed provided successive gaps of three have at least one gap of zero or one between them, with no gaps larger than three.

\subsection{The two free edges}

A permutation of \(0,\ldots,N\) gives \(N+1\) unordered pairs \((i,p(i))\) in which each rank occurs exactly twice. Conversely, make such pairs the edges of a multigraph on the ranks. A loop uses two occurrences of its vertex. Each component of this 2-regular multigraph is a cycle, possibly a loop or two parallel edges. Orient each cycle so that each vertex has one outgoing and one incoming edge. Sending each rank to the head of its outgoing edge gives a permutation with the given multiset of sums.

Keep the two selected edges distinguished, even when parallel or when other edges have their sums. Each has two separate slots for its ranks. Remove these edges temporarily. Orient all remaining cycles arbitrarily. We assign every slot a head or tail role with exactly one of each role at every rank. On ordinary edges the roles come from the chosen orientation. On the four free slots no pairing of a tail with a head is required.

\begin{itemize}
\tightlist
\item
  \textbf{Same cycle.} Removing the selected edges gives two paths, each joining an end of one selected edge to an end of the other. Orient both paths from the edge of smaller sum to the edge of larger sum, breaking a tie arbitrarily but consistently. Both slots of the former are free heads, and both of the latter are free tails.
\item
  \textbf{Different cycles.} Name the edges by the order of their endpoints, writing \(e=(a,b)\) and \(f=(c,d)\) with \(a<c\le d<b\). Indeed the vertex sets are disjoint, and if \(a<c\) and \(b<d\) then the sums differ by at least two. Orient the remaining path of the first cycle from \(b\) to \(a\) and that of the other from \(c\) to \(d\). Give \(e\) free head \(b\) and free tail \(a\), and \(f\) free head \(c\) and free tail \(d\).
\end{itemize}

These rules include paths of length zero. At a shared vertex of the selected edges this gives one free head and one free tail belonging to different edges. For a removed loop the two free slots at its vertex are one head and one tail. This verifies the role counts in all cases.

\subsection{One exchange}

Draw a directed graph on the slots, using two kinds of arcs.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each rank \(r=1,\ldots,N\), draw an arc from the head of rank \(r\) to the tail of rank \(r-1\).
\item
  On each ordinary edge draw an arc from its tail to its head.
\end{enumerate}

Every slot has indegree and outdegree at most one. Each free head has indegree zero and therefore starts a finite path, possibly of length zero. The two paths are disjoint, and the only possible ends are free tails and the single head of rank zero. Hence \textbf{at least one of the two paths goes from a free head to a free tail}.

Take one such path. Swap the ranks in the two slots on each of its arcs of the first kind. Those swaps are disjoint, as the first kind always goes from a head to a tail and each slot is in at most one such arc. The first free head loses one unit and the final free tail gains one. Every ordinary edge traversed has its tail increased by one and its head decreased by one. All other slots are unchanged. Thus every ordinary edge keeps its sum and each rank still occurs exactly twice.

If we have transferred a unit from the edge of smaller sum to the other, we are done. Either direction between different edges works when the sums are equal. In the same-cycle case the exchange always succeeds.

\subsection{Descent in the different-cycle case}

Use the nonnegative potential \[
 P=(c-a)+(b-d).
\] If the exchange did not succeed, the two selected sums have been preserved as a multiset and the potential drops by two.

\begin{itemize}
\tightlist
\item
  A transfer within \(e\) changes \((a,b)\) to \((a+1,b-1)\). A transfer within \(f\) changes \((c,d)\) to \((c-1,d+1)\). Both reduce the indicated distances by one each.
\item
  A transfer from the higher sum to the lower one merely exchanges the two consecutive sums. If \(f\) has the higher sum, then \(c-a=(b-d)+1\ge2\). The transfer decreases \(c\) and increases \(a\), so the first distance drops by two. If \(e\) has the higher sum, then \(b-d=(c-a)+1\ge2\). The transfer decreases \(b\) and increases \(d\), so the second distance drops by two.
\end{itemize}

The inequalities keep the endpoint order weakly nested after each of these changes. If an endpoint is shared, the selected edges now belong to the same component. Otherwise forget the roles and repeat in the new 2-regular multigraph with the same two distinguished edges. The decrease of \(P\) ensures termination. Reading off the final permutation proves Theorem 1.

\subsection{The underlying chip process}

Consider integer sites with finitely many chips. For a fixed integer \(t\ge1\) a legal step selects two chips at sites \(i\le j\) with \(j-i<t\) and sends them to \(i-1,j+1\). When \(i=j\) there must be two chips there.

\textbf{Reachability theorem.} A list of \(n\) integers with mean zero can be reached from \(n\) chips at zero exactly when every interval \([a,b]\) of integers inside the target hull contains at least \(\lfloor(b-a)/t\rfloor\) entries, counted with multiplicity.

For \(t=2\), every step preserves realizability as permutation displacements, so the theorem gives arbitrary repeated parent ranks subject to the mean and this density condition. The reachability statement for general \(t\) is about chips alone.

\subsection{Necessity}

The density bound holds initially and is preserved. Consider first a nonsingleton interval in the old hull. A step at just one site of that interval can lose a chip from it only by firing two chips together at its boundary. In that case the rest of the interval already met its bound, and gains one.

For a step with two distinct sites, if just one site lies in the interval it moves away from the outside site, so the interval loses nothing. If both sites lie inside, loss requires one of them at the boundary, say \(i=a\). If \(j=b\), then \(b-a<t\) and the required bound is zero. Otherwise the smaller interval \([j+1,b]\) gains one chip, which suffices since the removed initial part has length \(j-i+1\le t\). The right boundary is symmetric. A singleton has bound zero. Any newly added endpoint of the hull has a chip, which preserves the bound for intervals extending to it. Interior subintervals where no chip moves out retain the bound as well.

\subsection{Sufficiency}

Write \(c_i\) for the target counts. Define \[
 u_i=\begin{cases}
 \sum_{j<i}(i-j)c_j & i\le0,\\
 \sum_{j>i}(j-i)c_j & i\ge0 .
 \end{cases}
\] The two formulas agree at zero by the mean. This finite nonnegative integer vector has second difference \[
 \Delta u_i=u_{i-1}-2u_i+u_{i+1}=c_i-n[i=0].
\] It vanishes outside the open interval between the extremes. A step from \(i,j\) has the net effect \(\Delta {\bf1}_{[i,j]}\) on counts, including the case \(i=j\).

Start with \(r=u\) and maintain current counts \(c-\Delta r\). While \(r\) is nonzero take a maximal consecutive plateau \([L,R]\) of the positive global maximum. The current number of chips there is \[
 \sum_{v=L}^R c_v + (r_L-r_{L-1})+(r_R-r_{R+1})
 \ \ge\ \left\lfloor\frac{R-L}{t}\right\rfloor+2.
\] If no two chips there were at distance less than \(t\), at most \(\lfloor(R-L)/t\rfloor+1\) could fit. Choose a legal pair there. Decrement \(r\) by one on the interval between their sites, inclusively. This preserves the invariant and nonnegativity and strictly decreases \(\sum r_i\). At termination the required list has been attained.

\subsection{Reading the condition from the sorted list}

For \(d_0\le \cdots \le d_{n-1}\) the interval condition is equivalent to \[
 d_j-d_i\le t(j-i)+1\qquad (i<j).
\] Indeed, the open interval between the two entries contains at most \(j-i-1\) entries. If their distance is at least two, the interval condition gives \(\lfloor(d_j-d_i-2)/t\rfloor\le j-i-1\). Conversely, for an interval \([a,b]\) in the hull with entries on both sides, use the last entry below \(a\) and the first above \(b\). With \(k\) entries inside, \(b-a+2\le t(k+1)+1\) gives \(k\ge\lfloor(b-a)/t\rfloor\). If an endpoint equals the hull boundary, the same inequality follows by using the first or last list entry there, shrinking the index difference by one for each such boundary.

For \(t=2\), this says every successive gap is at most three and between any two successive gaps of three there must be a gap of at most one. To see it, subtract two from every successive gap. Every consecutive sum in the resulting word must be at most one, exactly the stated rule.

For \(t=1\) the ordinary equal-site spreads alone suffice when the bound is \(b-a\). This includes every gapless target. For a gapless target one can fire the leftmost maximizer at every step. Before each such firing at \(h\) the current support has at most one missing interior site, namely \(h-1\). Indeed the superlevel sets of \(u\) are intervals containing zero. During the pass through the superlevel interval \([L,R]\) at maximum \(m\), the remaining counts there are \(m-1\) to the left of \(h\) and \(m\) from \(h\) on. Outside that interval they still equal \(u\le m-1\). Hence \(c-\Delta r\ge c\) on \([L,R]\) except possibly at \(h-1\), and no chip can yet be farther outside than \(L-1\) or \(R+1\).

The cutoff two cannot be raised to three in this implication. Take \(n=3(2l+1)\) for \(l\ge1\), with \(3l+1\) copies each of \(-3,3\) and one zero. The sorted gaps are at most three, so the chip criterion for three holds. A realizing permutation would preserve each residue class modulo three and move each member by at most one position within it. Each odd class would then require a fixed point (the only nontrivial cycles are adjacent swaps). There is just one zero.

\subsection{Displacements and repeated parents}

Put \(N=n-1\) and translate \(D\) to \(S=N+D\). Starting at \(n\) copies of \(N\), the chip-firing argument gives a legal sequence of the spreads of Theorem 1 to \(S\). The initial permutation is \(p(i)=N-i\). Apply Theorem 1 at each step, or keep the unordered pairs throughout and orient them just once at the end. Then \(\pi(N-i)=p(i)\) gives the required displacements. This proves Theorem 2.

For any one block of prescribed parents, subtract the specified block center from its parent ranks. The sum-zero condition is necessary for every permutation. Under the density condition above it is sufficient. The proof does not place the parents or decide which blocks can occur together in a construction of a whole tree.

\subsection{Size and checks}

Each exchange can use linear time to orient the components and follow the two paths. At most \(N+1\) exchanges suffice per spread. Each spread increases the sum of squared deviations from \(N\) by at least two, hence Theorem 2 uses at most \(\frac12\sum_{d\in D}d^2\) spreads. The density bound implies the width is at most \(2n-1\), giving a straightforward polynomial construction.

\subsection{A block between distinct parents}

The following problem concerns the vacant interval of a partial labeling. We only require that the existing ranks are distinct and that the existing lengths are distinct with the stated complement.

Suppose a partial labeling leaves a consecutive interval of \(n\) empty ranks and precisely the lengths \(1,\ldots,n\) unused. All missing vertices are leaves with \textbf{distinct} prescribed old parents. Translate the empty ranks to \(0,\ldots,n-1\). The parents have ranks \[
 -1-l\quad(l\in L),\qquad n+r\quad(r\in R)
\] for two sets of nonnegative offsets. Put \(a=|L|\), \(b=|R|\), \(n=a+b\ge1\) and \[
 H=\sum L+\sum R,\qquad d=ab-H.
\]

\textbf{Theorem.} A completion exists exactly when \(d\) is nonnegative and even, apart from the single pattern \[
 L=R=\{0,1,2,4\}.
\] More generally, for an integer \(t\ge1\) require \(t\) bijections from parents to empty ranks with each missing length occurring \(t\) times in aggregate. Repetitions of a bijection are allowed. The exact test is \(d\ge0\) and \(td\) even, with that same exception \textbf{only for \(t=1\)}.

In particular the fractional condition is simply \(H\le ab\), and two equally weighted bijections suffice whenever any fractional solution exists. In every such instance there is a single bijection with at most one missing length. When a length is necessarily missing it can be replaced by one smaller by one for odd \(d\), or by two in the exceptional case. These distances are sharp by parity.

This concerns a prescribed unfinished labeling. An actual example of the exception starts from a ten-vertex path, labeled in order \(0,9,1,8,2,7,3,6,4,5\). Shift the five large labels up by eight. Its lengths decrease from 17 to 9. Prescribe one leaf at each rank in \(\{4,3,2,0,13,14,15,17\}\). This tree is a caterpillar and is graceful. The fixed path labeling cannot extend even though the eight leaves pass the fractional test and the length-sum parity test.

\subsection{1. The four-column input}

We use Yusong Wu, \emph{Tight-Budget Permutations and a Four-Column Pairing Theorem}, Theorem 2.1 (verification repository). In each of two rows, match a set of offsets to a set of slots of the same size. All entries are nonnegative integers. Write \(I_m=[0,m-1]\). If all four columns have total sum \(\binom{n}{2}\) for \(n\) pairs, then one can realize \(I_n\) as the combined paired sums except precisely when the two sizes are equal and positive and neither row can supply \(n-1\). Wu's result lets the slot columns be arbitrary sets. Our extra condition here is that they occupy a single interval together after one of them is reflected.

Write \(\omega(C)=\sum C-\binom{|C|}{2}\) and \(\Phi(S)=\{n-1-i:i\in I_n\setminus S\}\). Then \(\Phi\) is an involution and \(\omega(\Phi(S))=\omega(S)\) by summation. A single assignment uses the slots \(S\) on the left and \(\Phi(S)\) on the right, where slots on each side are counted from that side. The paired sums equal the lengths minus one. Their total is \[
 H+\binom{a}{2}+\binom{b}{2}+2\omega(S)
 =\binom{n}{2}-d+2\omega(S).
\] Hence \(d=2\omega(S)\) is necessary. For \(t\) assignments the sum of these weights must be \(td/2\), proving both general obstructions. The inequality also holds for fractional edge assignments, since the left slot weights lie in \([0,1]\) and sum to \(a\), so their positional sum is at least \(\binom a2\). Equivalently a doubly stochastic matrix is a convex combination of permutation matrices.

For \(d\ge0\) the offset sets give \[
 0\le d\le ab-\binom a2-\binom b2
   =\frac{n-(a-b)^2}{2}\le\min(a,b).
\] Every weight \(w\) in this range is attained by an \(a\)-subset of \(I_n\). For \(w=0\) take \(I_a\), and otherwise increase its largest element by \(w\). For \(w\ge2\) an alternative is to increase its last \(w\) elements by one.

\subsection{2. Integral completion}

Take \(S\) of weight \(d/2\) when \(d\) is even. By Wu only equal sizes \(a=b=k\) require a test. All entries lie in \(I_n\) because the sum of the four nonnegative column weights is \(k\). The first row misses sum \(n-1\) exactly when \(L=\Phi(S)\), by disjointness and equal sizes. The second misses it exactly when \(R=S\). Thus at most one \(S\) can fail. If both fail to supply the sum, all four weights are \(d/2\), so \(k=4(d/2)\). This excludes weight zero. At weights at least two choose another set. Weight one forces \(k=4\) and the only possible \(S\) is \(\{0,1,2,4\}\), fixed by \(\Phi\). This proves the classification.

When \(d\) is odd increase the largest offset on one side by one. Both sides are nonempty. At least one choice avoids the exception, since hitting it requires the unchanged side to equal the exceptional set and the changed side to differ from it. Solve the modified instance and return the affected parent to its old position. One length falls by one. In the exceptional instance itself increase the largest left offset by two and repeat. These are formal changes of an offset inside the matching calculation. They require no new vertex or free rank in the original tree.

\subsection{3. Two equally weighted assignments}

For \(d=0\) repeat an exact assignment. Otherwise choose two \(a\)-subsets \(S,T\) of \(I_n\) with \(\omega(S)+\omega(T)=d\). Solve the two four-column problems with the same offset sets \(L,R\) but respective slot columns \[
 (S,\Phi(T)),\qquad (T,\Phi(S)).
\] Each has the required total. Across the two problems every physical rank is used twice, since the first right side uses the complement of \(T\) physically, and the second the complement of \(S\). The two solutions give a 2-regular bipartite multigraph between parents and ranks, with each length appearing twice. Alternating the edges of every cycle decomposes this multigraph into the two required bijections.

When \(a=b=k\), the only possible failures of the two matchings require \((S,T)=(\Phi(L),R)\) or its reverse. For \(d\ge2\) choose between weight pairs \((0,d)\) and \((1,d-1)\) to avoid the one forbidden unordered pair. For \(d=1\) a failure forces \(k=2\) since the four weights in the failing array sum to \(2d=k\). It requires \(L=\{0,1\},R=\{0,2\}\) up to reflection. For physical ranks \(0,1,2,3\) use these pairs of actual parents and decompose as above. \[
 (-1,-2),\quad(-1,4),\quad(-2,6),\quad(4,6).
\] This proves the assertion for pairs, including the eight-leaf exception.

\subsection{4. All sample sizes}

Only the exceptional instance with odd \(t\ge3\) remains. For ranks \(0,\ldots,7\) in order take the following triples of actual parents. \[
\begin{array}{rrrr}
 (-2,-3,-5)&(-1,-1,-5)&(-2,-2,-3)&(-5,10,10)\\
 (-1,10,12)&(-3,9,12)&(9,9,12)&(8,8,8).
\end{array}
\] Every parent and length occurs three times. A regular bipartite multigraph decomposes into perfect matchings by Hall's theorem and successive deletion. Combine the resulting three bijections with pairs from §3 to get every odd size at least three. In all other cases an exact assignment or repetitions of a pair suffice.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/prescribed-leaf-insertion/tree/v1.0}{versioned repository} includes the source and replay instructions. Python checks exchanges, chip reachability and the two-sided test on finite inputs. Lean checks the displacement and quadratic potential identities. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.

\end{document}